\documentclass[11pt,a4paper]{article}
\usepackage[margin=24.5mm,top=21mm,bottom=21mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,tikz,microtype}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A characterization of word-representable planar graphs by cyclic orders and partition inequalities},pdfauthor={Adam Henriksson},pdfsubject={Revised 25 December 2026},pdflang={en-GB}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\sig}{\sigma}
\newcommand{\sm}{\setminus}
\newcommand{\cl}{K_4}
\begin{document}
\begin{center}
{\LARGE\bfseries A characterization of\\[3pt] word-representable planar graphs\\[3pt] by cyclic orders and partition inequalities\par}
\vspace{8pt}{\large Adam Henriksson}\par
First version 20 November 2026\quad$\cdot$\quad Revised 25 December 2026
\end{center}
\begin{abstract}
A word represents a graph if it contains every vertex and each pair of distinct vertices alternates exactly when the two vertices are adjacent. We prove that a finite simple planar graph is word-representable if and only if its triangles admit cyclic orders satisfying two local conditions and a family of partition inequalities. Triangles sharing an edge must traverse it in the same direction whenever their third vertices are nonadjacent. On each four-clique the four orders must come from a single cyclic order of its vertices. After splitting the blocks along separating triangles, we test partition and copartition inequalities on the nontriangular faces of each piece. The local conditions settle every dual cut with only triangular faces on one side. For the remaining cuts we give a direct integrality proof. If the graph has $n$ vertices and the shared-edge condition links its triangles into $c$ components, recognition from adjacency alone takes $O(2^c(n+1)^{23})$ elementary operations. For every $t\geq3$, a graph on $3t+1$ vertices shows that tests with fewer than $t$ parts can miss a violation by one unit. The numbered results are formalized in Lean~4. A separate computation checks the criterion on all $39{,}740$ nonisomorphic simple 2-connected planar graphs with three to nine vertices.
\end{abstract}

\section{Introduction and main result}\label{sec:intro}
A word over the vertex set of a graph $G$ \emph{represents} $G$ if every vertex occurs and two distinct vertices $x$ and $y$ are adjacent exactly when they alternate. To test alternation, delete all letters except $x$ and $y$ and check that no two consecutive letters are equal. A graph that admits a representing word is \emph{word-representable}. The notion arose in work of Kitaev and Seif on the Perkins semigroup \cite{seif}. Kitaev and Pyatkin \cite{kp} gave the first systematic study. For an introduction see the survey \cite{kit} and the book \cite{kl}.

Halld\'orsson, Kitaev and Pyatkin \cite{hkp} characterized the word-representable graphs by orientations. An acyclic orientation is \emph{semi-transitive} if the vertices of every directed path with adjacent ends form a clique. Acyclicity forces every edge of that clique to point forward along the path. A graph is word-representable if and only if it has a semi-transitive orientation. In particular, every 3-colourable graph is word-representable. It is NP-complete to decide whether a given graph is word-representable, a result due to Limouzy \cite[Thm.~42]{kit}.

Kitaev \cite[\S\S8.2,~9]{kit} asks which planar graphs are word-representable. Triangle-free planar graphs are 3-colourable by Gr\"otzsch's theorem \cite[\S5.1]{diestel} and therefore word-representable \cite[Thm.~43]{kit}. The smallest non-word-representable graph, the wheel $W_5$ on six vertices, is itself planar \cite[\S6.1]{kit}. After work on triangulations of polyominoes \cite{akm,gk}, Glen \cite{glen} considered near-triangulations, that is, plane graphs in which every bounded face is a triangle, and showed that a $\cl$-free near-triangulation is word-representable if and only if it is 3-colourable. Chen, Kitaev and Sun treated face subdivisions of triangular grid graphs \cite{cksa} and triangulations of grid-covered cylinder graphs \cite{cksb}, and Hauser treated chordal near-triangulations \cite{hauser}. Alshammari \cite{alsh} classified families of Apollonian graphs with up to three changes of direction in their construction. Roy and Hariharasubramanian \cite{roy} characterized all word-representable near-triangulations by forbidden induced subgraphs. They relate this result to a decomposition of Salam et al.\ \cite{salam} along separating edges and triangles, and suggest studying clique separators with at most three vertices for general planar graphs \cite[\S4]{roy}.

We use separating triangles to reduce the problem to one about the faces of a plane graph. The starting point is a result of Kitaev, Salimov, Severs and \'Ulfarsson \cite[Prop.~3]{line}. In a \emph{uniform} representing word, in which all letters occur equally often, the letters of each clique recur in a fixed cyclic order. In particular, the word selects one of the two cyclic orders on each triangle. We determine when choices on opposite sides of a separating triangle agree and use planar duality to test whether a choice can be realized on each piece.

Section~\ref{sec:circular} relates these choices to circular orders of the vertices. Sections~\ref{sec:cuts} and~\ref{sec:joining} give the criterion for one piece and prove that the pieces can be joined. Sections~\ref{sec:examples}--\ref{sec:parts} give examples, a formulation with real face weights and a family requiring arbitrarily many parts. Section~\ref{sec:lean} describes the formal proof and the enumeration. Appendices~\ref{app:integral} and~\ref{app:algorithm} give the integrality proof and the recognition algorithm.

\paragraph{Conditions on the triangles.}
Let $G$ be a finite simple graph. A \emph{prescription} chooses one of the two cyclic orders of every triangle of $G$. A linear order of the vertices \emph{induces} a prescription by restricting the order to each triangle and reading the three vertices cyclically. A linear order is a \emph{topological order} of an orientation if every edge is directed from its earlier to its later end. All topological orders of the same orientation induce the same prescription, since the vertices of a triangle are already ordered by its edges. We say that a semi-transitive orientation \emph{realizes} this prescription. We write $\sig(u,v,x)=+1$ if the order chosen on the triangle $uvx$ is $(u,v,x)$, and $\sig(u,v,x)=-1$ otherwise. The sign does not change if $u,v,x$ are shifted cyclically, and it is reversed if two of them are exchanged. We use the following two conditions.
\begin{itemize}
\item[(D)] If $uv$ is an edge and $x,y$ are two nonadjacent common neighbours of $u$ and $v$, then $\sig(u,v,x)=\sig(u,v,y)$.
\item[(K)] On every $\cl$ in $G$, the four chosen orders are the restrictions of a single cyclic order of its four vertices.
\end{itemize}
The vertices $u,v,x,y$ in (D) induce a \emph{diamond}, a $\cl$ with one edge removed. Condition (D) requires the two triangles to traverse their common edge $uv$ in the same direction. If the orders are read from a uniform representing word, both conditions follow from \cite[Props.~3, 5]{line}.

\paragraph{Embeddings.}
We describe embeddings on the sphere by rotations \cite[\S3.2]{mt}. At each nonisolated vertex $x$, let $\rho_x$ be a cyclic permutation of its neighbours. We use the convention that $(\rho_x(y),x)$ precedes $(x,y)$ on the boundary walk with the face on the left. The orbits of $(x,y)\mapsto(\rho_x(y),x)$ thus give the facial boundary walks, read backwards. Let $f_0$ be the number of these orbits, $k$ the number of connected components of $G$, and $k_+$ the number of components that contain an edge. The rotations describe an embedding on the sphere if and only if
\[
 |E(G)|+k+k_+=|V(G)|+f_0 ,
\]
which is Euler's formula applied to each component separately. To obtain a common exterior face, we choose one face of each component that contains an edge and identify these faces. A graph without edges has just one face. This model is also the definition of planarity in the formal proof. Gonthier's formalization of the four-colour theorem defines planarity in a similar way, by permutations and Euler's formula \cite{gon}.

\paragraph{Terminal pieces.}
An isolated vertex or a block consisting of one edge imposes no conditions. Every other block of $G$ is 2-connected, and we embed it on an oriented sphere. If a triangle of the block has vertices on both of its sides, we split the block along this triangle into two graphs, one for each side. The triangle belongs to both graphs and bounds a face in each of them. We repeat this until no such triangle is left, and call the resulting graphs \emph{terminal pieces}. Condition (D) is always imposed on the original graph, so it also relates triangles that end up in different pieces, as in the right part of Figure~\ref{fig:cut}.

A terminal piece that is a $K_3$ or a $\cl$ needs no further test, because both orders of a $K_3$ can be realized, and a prescription on a $\cl$ can be realized exactly when it satisfies (K). Let $P$ be any other terminal piece, and let $D$ be its dual graph. The vertices of $D$ are the faces of $P$, and parallel dual edges are kept, so $D$ has one edge for every edge of $P$. We write $W$ for the set of triangular faces, $T$ for the set of the other faces, which we call \emph{terminals}, and $m=|E(D)|$ for the number of edges. For $w\in W$, traverse the boundary of $w$ with $w$ on the left, and put $a(w)=2$ if this traversal agrees with the prescribed cyclic order and $a(w)=1$ otherwise. The number $a(w)$ will be the outdegree of $w$ in an orientation of $D$. We write $a(L)=\sum_{w\in L}a(w)$ for $L\subseteq W$, and $K=m-a(W)$ for the total outdegree that is left for the terminals. For a set $S$ of vertices of $D$, let $g(S)$ be the number of dual edges with at least one end in $S$, and $i(S)$ the number of dual edges with both ends in $S$.

\paragraph{Face partitions.}
For every nonempty proper subset $X$ of $T$ we define
\begin{equation}
 f(X)=\min_{L\subseteq W}\{g(X\cup L)-a(L)\}-2 .          \label{eq:f}
\end{equation}
We will see in Section~\ref{sec:cuts} that $f(X)$ is an upper bound for the total outdegree of the faces in $X$. For each partition $\{X_1,\ldots,X_s\}$ of $T$ into $s\geq2$ nonempty parts we therefore require
\begin{equation}
 \sum_{j=1}^{s} f(X_j)\ \geq\ K,
 \qquad \sum_{j=1}^{s} f(T\sm X_j)\ \geq\ (s-1)K .       \label{eq:part}
\end{equation}
The right-hand sides come from the fact that every terminal lies in exactly one of the parts and in exactly $s-1$ of their complements. We call the two conditions the \emph{partition inequality} and the \emph{copartition inequality}, since the complements of the parts form a copartition of $T$. A piece with fewer than two terminals has no such partition and needs no test. Our main result is the following.

\begin{thm}\label{thm:main}
A finite simple planar graph is word-representable if and only if some prescription \emph{passes}, that is, satisfies \textup{(D)} and \textup{(K)} on the original graph and \eqref{eq:part} on every terminal piece with at least two nontriangular faces. More precisely, a prescription passes if and only if a semi-transitive orientation realizes it. In particular, the set of passing prescriptions does not depend on the embeddings or on the order of the splits.

Join two triangles whenever \textup{(D)} relates their signs, and let $c$ be the number of connected components of this auxiliary graph, including isolated triangles. Given the adjacency relation of a planar graph on $n$ vertices, it can be decided in $O(2^c(n+1)^{23})$ operations whether the graph is word-representable, where arithmetic operations, comparisons, relation tests and indexed table accesses have unit cost. For a fixed prescription the bound is $O((n+1)^{23})$.
\end{thm}

\section{Circular orders}\label{sec:circular}
We use circular orders because they restrict to subgraphs and can be joined when they agree on a shared triangle. To associate an orientation to the order, cut the circle between consecutive vertices and direct every edge from its earlier to its later end. Call the order \emph{valid} if this orientation is semi-transitive. Conversely, closing a topological order of a semi-transitive orientation gives a circular order. Thus by \cite{hkp} a graph is word-representable if and only if it has a valid circular order. Restriction to its triangles gives the induced prescription. We first check that validity is independent of the cut.

Call a simple cycle \emph{bad} in a circular order if its vertices appear around the circle in the order of the cycle, in one of the two directions, and its vertex set is not a clique. Then a circular order is valid if and only if it has no bad cycle. Indeed, if the orientation obtained from a cut is not semi-transitive, there is a directed path with adjacent ends whose vertex set is not a clique. Together with the edge between its ends, this path is a bad cycle. Conversely, start at the earliest vertex of a bad cycle and follow the cycle in the direction of increasing order, stopping just before returning to the start. This gives a directed path through all vertices of the cycle whose ends are adjacent, so the orientation is not semi-transitive. Since the definition of a bad cycle does not use the cut, validity does not depend on it either.

For uniform representing words, Kitaev and Pyatkin \cite{kp} proved that cyclic shifts preserve the represented graph (see also \cite[\S2]{hkp}). Kitaev and Sun \cite{ks} use this to show that any vertex of a word-representable graph can be made a source of a semi-transitive orientation. There is also a word analogue of the obstruction from a chordless cycle. Restrict a uniform representing word to the vertices of a chordless cycle of length at least four. No consecutive block of the restricted word lists all its vertices in cycle order \cite[Lemma~4]{line}.

\begin{lem}\label{lem:local}
A circular order of the diamond with central edge $01$ and nonedge $23$ is valid if and only if it gives $\sig(0,1,2)=\sig(0,1,3)$. On the oriented boundary of a tetrahedron, read the vertices of each face with its interior on the left. A circular order of the four vertices assigns a sign to each of these four triples. The sign vectors that occur are exactly the six vectors with two plus signs and two minus signs.
\end{lem}
\begin{proof}
We write each circular order with the vertex $0$ first. The six orders of $1,2,3$ then give the six rows of the following table. The faces of the tetrahedron are read as $(123),(032),(013),(021)$, and their signs are found by restricting the circular order to each of the four triples. The only cycle of the diamond whose vertex set is not a clique is the four-cycle $0,2,1,3$. It is bad exactly when $0$ and $1$ alternate with $2$ and $3$ around the circle, which gives the last column.
\begin{center}\small
\begin{tabular}{@{}ccc@{}}\toprule
Circular order & Oriented face signs & Diamond valid\\\midrule
$0123$ & $+\, -\, +\, -$ & yes\\
$0132$ & $-\, +\, +\, -$ & yes\\
$0213$ & $-\, -\, +\, +$ & no\\
$0231$ & $+\, -\, -\, +$ & yes\\
$0312$ & $+\, +\, -\, -$ & no\\
$0321$ & $-\, +\, -\, +$ & yes\\\bottomrule
\end{tabular}
\end{center}
The six sign vectors are exactly those with two plus signs. In the four valid rows, $2$ and $3$ lie on the same open arc between $0$ and $1$, so $\sig(0,1,2)=\sig(0,1,3)$. In the other two rows they lie on different arcs, and the two signs differ.
\end{proof}

\begin{lem}\label{lem:short}
If a circular order is not valid, it has a bad four-cycle or a bad chordless cycle of length at least five.
\end{lem}
\begin{proof}
Take a shortest bad cycle. If it has length four or is chordless, it has the required form. Otherwise a chord $uv$ splits it into two shorter cycles, whose vertices also appear in cyclic order around the circle. Neither of them is bad, since we chose a shortest bad cycle, so the vertex set of each is a clique. As the whole cycle is not a clique, there are two nonadjacent vertices $x$ and $y$ on it, and these lie on different sides of the chord. Both are adjacent to $u$ and $v$, and they lie on opposite arcs between $u$ and $v$. Hence $u,x,v,y$ is a bad four-cycle.
\end{proof}

\section{Dual cuts and integral outdegrees}\label{sec:cuts}
Each split produces two induced subgraphs of the block. They have only the three vertices of the triangle in common, and no edge joins a vertex that lies only in one of them to a vertex that lies only in the other. Both graphs are again 2-connected. To see this, delete one vertex and take a path in the rest of the block between two vertices of the same side. If the path leaves this side, it does so at one vertex of the triangle and returns at another, so the part in between can be replaced by the edge that joins these two vertices.

In a terminal piece every triangle bounds a face. If a terminal piece contains a $\cl$, a further vertex would lie in one of the four triangular regions of this $\cl$, and the boundary of this region would be a triangle with vertices on both sides. Such a piece is therefore equal to the $\cl$. Hence every terminal piece other than $K_3$ and $\cl$ is $\cl$-free, and the only cycles in it whose vertex sets are cliques are its triangles.

The number of splits is at most linear in the number of vertices. If a block with $q\geq4$ vertices is split along a triangle, the two sides have $q_1,q_2\geq4$ vertices with $q_1+q_2=q+3$. Thus $(q_1-4)+(q_2-4)=q-5$, and by induction there are at most $q-4$ such splits in total. To include separations into components and at cut vertices, assign an $n$-vertex graph the potential $\max(2n-3,0)$. A split at a cut vertex gives two graphs with at least two vertices each and $n+1$ vertices in total, so it decreases the sum of the potentials by one. Separating disjoint components decreases it by at least one, even for isolated vertices. For each block of order $q\geq4$, the bound $q-4$ on the number of triangle splits is less than its potential. Thus there are at most $\max(2n-3,0)$ splits altogether.

We now translate the problem to the dual graph. Given an orientation of a plane graph, we direct every dual edge from the face on the left of the primal edge to the face on its right. Consider a simple cycle and traverse it with a region on its left. An edge that is directed along the traversal gives a dual arc that leaves the region, and an edge that is directed against the traversal gives a dual arc that enters it. This is the usual duality between cycles and cuts in plane graphs \cite[\S4.6]{diestel}. In particular, an orientation is acyclic if and only if every dual cut has arcs in both directions, that is, if and only if the dual orientation is totally cyclic.

For semi-transitivity, we need more arcs in some of the cuts. Suppose that exactly one edge of a simple cycle is directed in one of the two directions. Then the other edges form a directed path, and the ends of this path are joined by the remaining edge. In a semi-transitive orientation the vertex set of such a cycle must therefore be a clique. Hence in such an orientation every cycle whose vertex set is not a clique has at least two edges in each direction. Collins, Kitaev and Lozin \cite[Lemma~1]{ckl} give this observation for four-cycles in $\cl$-free graphs (see also \cite{akm}). Kitaev and Pyatkin \cite[Lemma~2]{kpt} give it for cycles of arbitrary length. On triangle-free graphs, the orientations with this property on every cycle are the diagrams of partially ordered sets, which were studied much earlier \cite{hmw,pretzel}. Conversely, suppose that every simple cycle has at least one edge in each direction, and at least two if its vertex set is not a clique. Then the orientation is acyclic, and the same argument shows that it is semi-transitive. The following lemma states this in terms of cuts.

\begin{lem}\label{lem:cuts}
Let $P$ be a terminal piece other than $K_3$ and $\cl$. For $\varnothing\ne S\subsetneq V(D)$, call $S$ and its complement the \emph{shores} of the cut that they define. Put $h(S)=1$ if one of the shores is a single triangular face, that is, if $S=\{w\}$ or $V(D)\sm S=\{w\}$ for some $w\in W$, and put $h(S)=2$ otherwise. An orientation of $P$ is semi-transitive if and only if every such cut has at least $h(S)$ arcs in each direction.
\end{lem}
\begin{proof}
Suppose first that the orientation is semi-transitive. Traverse every primal edge of the cut so that $S$ lies on its left. If we go around a vertex, the sectors that belong to $S$ are entered and left alternately, so the same number of these edges is traversed into the vertex and out of it. By following unused edges until a vertex is repeated, we can therefore split the boundary of $S$ into edge-disjoint simple cycles that respect the traversal. As the orientation is acyclic, each of these cycles has at least one edge that agrees with its traversal and at least one that opposes it. If there are two or more cycles, this gives at least two arcs in each direction, which is enough.

For the other cases we need the correspondence between simple cycles and shores. We derive it from the rotations, for an arbitrary plane graph $G$ with $k$ components, since it is used again in Section~\ref{sec:weights}. The dual graph is connected, since going around a vertex links the faces at this vertex, and since the components share the exterior face. Hence only the empty set and the set of all faces have an empty boundary. Taking the boundary is a linear map over $\mathbb F_2$ from face sets to edge sets. Its image lies in the cycle space by the preceding argument, and its kernel has dimension one. The image therefore has dimension equal to the number of faces minus one. By Euler's formula this number is equal to $|E(G)|-|V(G)|+k$, which is the dimension of the whole cycle space. Every simple cycle is therefore the boundary of a set of faces, and this set is unique up to taking the complement. Since the same number of edges is traversed into and out of every vertex, the traversal with the set on the left runs through the cycle in one direction. For a given direction of the cycle, exactly one of the two sets thus lies on the left.

Now suppose that the boundary of $S$ is a single simple cycle. If it is a triangle, this triangle bounds a face of $P$, so one of the shores is a single triangular face and $h(S)=1$, and acyclicity gives at least one arc in each direction. If the cycle is longer, its vertex set is not a clique, and it has at least two edges in each direction. This proves the first implication. The left part of Figure~\ref{fig:cut} shows a cut whose boundary has two cycles.

Conversely, suppose that all cuts satisfy the bounds, and let a simple cycle of $P$ be given. The set of faces on one side of it is a shore whose boundary is exactly this cycle. A shore that is a single triangular face has a triangle as its boundary. The bounds therefore give at least one edge in each direction on every triangle, and at least two on every other cycle. The cycle criterion above gives semi-transitivity.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[line cap=round,scale=.78,font=\small]
\begin{scope}
\foreach \j in {0,1,2}{\coordinate (O\j) at ({90+120*\j}:1.6);
 \coordinate (I\j) at ({90+120*\j}:.72);}
\draw[very thick] (O0)--(O1)--(O2)--cycle;
\fill[black!12] (I0)--(I1)--(I2)--cycle;
\draw[very thick] (I0)--(I1)--(I2)--cycle;
\foreach \j in {0,1,2}{\draw (O\j)--(I\j);}
\node at (0,0) {$S$};
\node[right] at (1.1,.88) {$S$ (exterior)};
\end{scope}
\begin{scope}[shift={(6.7,0)}]
\coordinate (u) at (-1.35,0);\coordinate (v) at (1.35,0);\coordinate (w) at (0,1.5);
\coordinate (x) at (0,.53);\coordinate (y) at (0,-1.05);
\draw[very thick] (u)--(v)--(w)--cycle;
\draw (u)--(x)--(v) (u)--(y)--(v);
\foreach \n/\p in {u/left,v/right,w/above,x/above,y/below}{
 \fill (\n) circle(1.7pt) node[\p] {$\n$};}
\end{scope}
\end{tikzpicture}
\caption{Left: a plane prism. The shore $S$ consists of the two triangular faces, and its boundary has two cycles. Right: a split along $uvw$ separates $x$ from $y$, but condition (D) still relates the triangles $uvx$ and $uvy$.}
\label{fig:cut}
\end{figure}

We now express the bounds of Lemma~\ref{lem:cuts} by outdegrees. For an orientation of $D$, let $x(v)$ be the outdegree of $v$, and write $x(S)=\sum_{v\in S}x(v)$, so that $x(V(D))=m$. There are $x(S)-i(S)$ arcs that leave $S$ and $g(S)-x(S)$ arcs that enter it, so the bounds for the two directions are
\begin{equation}
 i(S)+h(S)\ \leq\ x(S)\ \leq\ g(S)-h(S).                 \label{eq:cut}
\end{equation}
The lower bound for $S$ is the same as the upper bound for the complement of $S$. Conversely, an integral vector $x$ with $x(V(D))=m$ that satisfies \eqref{eq:cut} for every nonempty proper subset $S$ of $V(D)$ is the outdegree vector of some orientation of $D$. This follows from a criterion of Hakimi \cite{hak}, and for completeness we include a short proof. Give every vertex $v$ exactly $x(v)$ slots, where $x(v)\geq0$ by the bound for $S=\{v\}$. We want to match every edge of $D$ to a slot at one of its ends, which then becomes its tail. If $S$ is the set of all ends of a given collection of edges, the collection has at most $i(S)\leq x(S)$ edges, where for $S=V(D)$ we use the total $m$. By Hall's theorem \cite[\S2.1]{diestel} there is a matching of all edges, and since there are exactly $m$ slots, every slot is used.

On a triangular face $w$, the outdegree is the number of boundary edges that are directed along the traversal with $w$ on the left. In an acyclic orientation, it is two if the traversal has the same cyclic order as a topological order, and one if it has the reverse order. An acyclic orientation therefore induces the given prescription on $P$ if and only if $x(w)=a(w)$ for all $w\in W$, which we write as $x|_W=a$. For a single piece, it thus remains to decide whether there is an integral vector with total $m$ and $x|_W=a$ that satisfies \eqref{eq:cut}. The next lemma settles all cuts with only triangular faces on one side.

\begin{lem}\label{lem:pure}
Let $P$ be a terminal piece other than $K_3$ and $\cl$, and suppose that the prescription satisfies \textup{(D)}. Then
\begin{equation}
 i(L)+h(L)\leq a(L)\leq g(L)-h(L) \label{eq:pure}
\end{equation}
for every nonempty $L\subseteq W$ with $L\ne V(D)$. If $W=V(D)$, then $a(W)=m$.
\end{lem}
\begin{proof}
We call $\epsilon_w=2a(w)-3$ the \emph{facial sign} of $w\in W$. It is $+1$ if the traversal with $w$ on the left agrees with the prescription, and $-1$ otherwise. If two triangular faces share an edge, their third vertices are distinct, because $P$ is not a $K_3$, and nonadjacent, because $P$ is $\cl$-free. The two traversals run through the common edge in opposite directions, so by (D) the two faces have opposite facial signs. Let $d=|\delta(L)|$ be the size of the cut and let $b=\sum_{w\in L}\epsilon_w$. Every face in $L$ has three edges, and we add its facial sign once for each of them. The two contributions of an edge inside $L$ cancel, and we obtain
\[
  3b=\sum_{e\in\delta(L)}\epsilon_{\text{endpoint in }L},
  \qquad 3|b|\leq d.
\]
Since $2a(L)=3|L|+b$, $3|L|=2i(L)+d$ and $g(L)=i(L)+d$, we have $a(L)-i(L)=(d+b)/2$ and $g(L)-a(L)=(d-b)/2$. In particular, $d$ and $b$ have the same parity.

For $L\ne V(D)$ the boundary of $L$ splits into simple cycles of $P$, so $d\geq3$. If $d=3$, the boundary is a triangle and bounds a face, so $h(L)=1$, and $|b|\leq1$ gives the claim. If $d\geq4$, then $d-|b|$ is an even integer with $d-|b|\geq2d/3>2$. It is therefore at least four, and both $(d+b)/2$ and $(d-b)/2$ are at least two. This proves \eqref{eq:pure}. If $L=W=V(D)$, then $d=b=0$, and hence $a(W)=3|W|/2=m$.
\end{proof}

It remains to choose the outdegrees of the terminals. Problems of this kind belong to the theory of graph orientations with cut requirements \cite{frank} and of submodular flows \cite{eg}. Partition inequalities allow us to eliminate the unknown terminal outdegrees.

\begin{prop}\label{prop:integer}
Let $P$ be a terminal piece other than $K_3$ and $\cl$, and fix a prescription that satisfies \textup{(D)}. There is an integral vector $x$ with total $m$ and $x|_W=a$ that satisfies \eqref{eq:cut} for every nonempty proper subset $S$ of $V(D)$ if and only if \eqref{eq:part} holds for every partition of $T$ into at least two parts. If there is a real vector with these properties, there is also an integral one.
\end{prop}
\begin{proof}
Lemma~\ref{lem:pure} settles the cuts with one shore contained in $W$. For all other cuts both shores meet $T$ and $h=2$. If we fix a nonempty proper subset $X$ of $T$, the upper bounds in \eqref{eq:cut} for the sets $X\cup L$ with $L\subseteq W$ together say that $x(X)\leq f(X)$, and the lower bounds follow from the upper bounds for the complements. We therefore look for a vector on $T$ with total $K$ and with $x(X)\leq f(X)$ for every nonempty proper $X\subset T$. For $T=\varnothing$ the total is correct by Lemma~\ref{lem:pure}, and for $|T|=1$ the only coordinate is $K$ and there are no further conditions.

Let $|T|\geq2$. We show that $f$ is \emph{crossing-submodular}, that is,
$f(X)+f(Y)\geq f(X\cap Y)+f(X\cup Y)$ whenever $X\cap Y$, $X\sm Y$, $Y\sm X$ and $T\sm(X\cup Y)$ are nonempty. The function $g$ is a sum over the edges of $D$, in which every edge contributes one to each set that it meets. Each of these contributions is submodular, so $g$ is submodular, and $g(Y)-a(Y\cap W)$ is submodular as well. For fixed $X\subseteq T$, minimize $g(Y)-a(Y\cap W)$ over all $Y$ with $Y\cap T=X$. The result is again submodular, because the intersection and the union of two minimizing sets are candidates for the intersection and the union of their parts in $T$. If we restrict to nonempty proper sets and subtract two, we obtain the integer-valued crossing-submodular function $f$.

If a real vector satisfies the bounds, we add them over the parts of a partition and over their complements, and obtain the two inequalities in \eqref{eq:part}. Conversely, if \eqref{eq:part} holds for all partitions, the partition and copartition criterion for crossing-submodular functions \cite{fuj}, \cite[Thm.~49.10]{sch} gives an integral vector with total $K$. In Appendix~\ref{app:integral} we give a direct proof of the case needed here, in which the coordinates are determined one at a time.
\end{proof}

\section{Joining pieces and testing a prescription}\label{sec:joining}
Gluing two word-representable graphs at a vertex preserves word-representability. Gluing them along an edge or a triangle can destroy it \cite[\S5.4.3]{kl}, \cite[\S7.3]{kit}. Related questions for other graph operations are studied by Choi, Kim and Kim \cite{ckk}. In our case the prescription fixes the order on the shared triangle, and (D) relates the triangles on its two sides. We now show that this is sufficient, which proves the first part of Theorem~\ref{thm:main}.

Suppose first that a semi-transitive orientation is given, and consider the prescription that it realizes. Close a topological order to obtain a valid circular order. Its restriction to any induced subgraph is valid, since a bad cycle there would also be bad in the original graph. Hence (D) and (K) hold by Lemma~\ref{lem:local}, and \eqref{eq:part} holds on every terminal piece other than $K_3$ and $\cl$ by Lemma~\ref{lem:cuts} and Proposition~\ref{prop:integer}. The prescription therefore passes.

Conversely, let a prescription be given that passes. We first find a valid circular order with the prescribed signs on every terminal piece. On a $K_3$ we take the prescribed order, and on a $\cl$ the order given by (K). On any other piece, Proposition~\ref{prop:integer} gives an integral outdegree vector, and by the matching argument of Section~\ref{sec:cuts} there is an orientation with these outdegrees. It is semi-transitive by Lemma~\ref{lem:cuts}, and since $x|_W=a$, it induces the prescribed signs.

We now reverse the splits one by one. Suppose that two graphs were separated by a split and that we have a valid circular order with the prescribed signs on each of them. Both orders agree on the shared triangle, so we can align the two circles at its three vertices. These vertices leave three gaps, and in each gap we merge the two lists of further vertices in an arbitrary way that keeps the order within each list. Every triangle of the joined graph lies in one of the two graphs, so all signs are preserved.

It remains to show that the new circular order is valid. By Lemma~\ref{lem:short} it suffices to rule out bad chordless cycles and bad four-cycles. A bad cycle must have vertices strictly on both sides of the shared triangle, since the two original orders are valid. A chordless cycle of length at least four contains at most two vertices of the triangle, and if it contains two, they are consecutive. Deleting the shared vertices leaves a connected subgraph, which must lie strictly on one side. If a four-cycle with a chord has vertices strictly on both sides, it has one vertex on each side and two vertices in the shared triangle. These four vertices induce a diamond. By (D), the two vertices outside the triangle lie on the same arc between the two shared vertices, so the four-cycle is not bad by Lemma~\ref{lem:local}.

Reversing all triangle splits gives a valid order on each block of at least three vertices. Any order works on a smaller block. Two blocks with a common cut vertex can be joined by aligning their circular orders at this vertex, since every cycle lies in one block. The orders of different components can be placed one after the other. This gives a valid circular order of the whole graph that induces the given prescription, and proves the equivalence in Theorem~\ref{thm:main}. The passing prescriptions are thus exactly those that are realized by semi-transitive orientations, and this description uses neither the embeddings nor the splits.

\paragraph{Rooted flows for a fixed prescription.}
For a fixed prescription, the inequalities in \eqref{eq:part} can be replaced by a linear program of polynomial size. Suppose that (D) and (K) have been checked, and consider a terminal piece other than $K_3$ and $\cl$ with $|T|\geq2$. For each dual edge $e=ij$ we introduce two capacities $p^e_{ij},p^e_{ji}\geq0$ with sum one, and for each $w\in W$ we require that the outgoing capacities at $w$ sum to $a(w)$. We choose a root $r\in T$. For each $v\in T\sm\{r\}$ we require a flow of value two from $r$ to $v$ and another one from $v$ to $r$. Each of these flows has its own variables $F^e_{ij}$ with $0\leq F^e_{ij}\leq p^e_{ij}$, and its net outflow is two at the source, minus two at the sink, and zero at all other vertices. All flows use the same capacities. Each flow must satisfy the capacity bounds separately.

We claim that this system has a solution if and only if the prescription satisfies \eqref{eq:part} on the piece. Suppose first that there is a solution. If both shores of a cut meet $T$, the cut separates $r$ from some terminal $v$, and the two flows between $r$ and $v$ force a capacity of at least two in each direction. If one shore is contained in $W$, the capacities in the two directions are determined by $a$, and they are large enough by Lemma~\ref{lem:pure}. The total outgoing capacities of the vertices therefore form a real vector that satisfies \eqref{eq:cut}, and Proposition~\ref{prop:integer} applies.

Conversely, suppose that \eqref{eq:part} holds, and take an orientation of $D$ that realizes an integral vector from Proposition~\ref{prop:integer}. We give each arc the capacity one in its direction and zero in the other direction. The required flows then exist by the max-flow min-cut theorem \cite{ff}. They can also be found directly, as follows. For distinct $s,t\in T$, we decrease the outdegree of $s$ by two and increase that of $t$ by two. The new vector still has the total $m$ and is at least $i(S)$ on every set $S$. Indeed, only a set that contains $s$ but not $t$ loses two, and for such a set \eqref{eq:cut} holds with $h(S)=2$. By the matching argument of Section~\ref{sec:cuts}, there is an orientation with the new outdegrees. The edges on which the two orientations differ, taken in their original direction, have net outflow two at $s$, minus two at $t$ and zero elsewhere, so they form a flow of value two from $s$ to $t$. This gives all $2(|T|-1)$ flows with the same capacities.

\paragraph{Recognition from adjacency.}
The system of flows has polynomial size, but the terminal pieces have to be known before it can be set up. Appendix~\ref{app:algorithm} contains a second algorithm that uses only the adjacency relation. In each component of the auxiliary graph of Theorem~\ref{thm:main}, the sign of one triangle determines all the others. We test the $2^c$ choices of these initial signs and discard any choice inconsistent with (D) or (K). For each remaining choice, the algorithm looks for an approximate solution of a bounded system of integer equations. This is sufficient, because by the partition inequalities a small enough error already implies that the prescription can be realized exactly. The bound on the number of operations in Appendix~\ref{app:algorithm} proves the second part of Theorem~\ref{thm:main}.

\section{Consequences and small examples}\label{sec:examples}
\paragraph{Near-triangulations.}
A 2-connected near-triangulation has an embedding with at most one nontriangular face. Each split adds only a triangular face to either side. Thus no terminal piece has more than one terminal, and (D) and (K) suffice. Roy and Hariharasubramanian \cite{roy} give a characterization by forbidden induced subgraphs. If the given block is $\cl$-free, the sign of one triangle determines all the others. This is immediate for $K_3$. Otherwise, two triangular faces that share an edge have distinct, nonadjacent third vertices. By (D) they have opposite facial signs. The triangular faces form a triangulated disc or sphere and are connected through shared edges. A nonfacial triangle shares an edge with a triangular face, so (D) determines its sign as well. It remains to check consistency. This agrees with Glen's characterization of $\cl$-free near-triangulations by 3-colourability \cite{glen}.

\paragraph{Triangle-free planar graphs.}
For a 2-connected block without triangles we have $W=\varnothing$, $T=V(D)$ and $K=m$. Let $\mathcal P$ be a partition of $T$ into $s\geq2$ parts, and let $e(\mathcal P)$ be the number of dual edges that join different parts. The sum of $g(X)$ over the parts is $m+e(\mathcal P)$. Since $g(T\sm X)=m-i(X)$, the sum of $g(T\sm X)$ is $(s-1)m+e(\mathcal P)$. Both inequalities in \eqref{eq:part} therefore reduce to $e(\mathcal P)\geq2s$. The boundary of every nontrivial dual cut splits into cycles of length at least four, so each such cut has at least four edges. If we add the sizes of the cuts around the $s$ parts, every edge between different parts is counted twice, and we obtain $2e(\mathcal P)\geq4s$. This proves again that triangle-free planar graphs are word-representable \cite[Thm.~43]{kit}. Haff, Murty and Wilton \cite[Prop.~3]{hmw} already obtained orientations with at least two edges in each direction on every cycle of such a graph, as a consequence of Gr\"otzsch's theorem. In the dual graph, the statement is the four-edge-connected case of the orientation theorem of Nash-Williams \cite{nw}. More generally, Limouzy \cite[Thm.~41]{kit} observed that the triangle-free word-representable graphs are exactly the cover graphs of posets, using the $2$-good orientations of Pretzel \cite{pretzel}.

\paragraph{The triangular prism.}
The two triangles of a plane triangular prism have no common vertex, so all four prescriptions satisfy (D) and (K). The other three faces are quadrilaterals, and by \eqref{eq:cut} each of them must have outdegree two. Since the prism has nine edges, the outdegrees of the two triangles must add up to three, so the two facial signs are opposite. Both choices with opposite signs occur. If we orient the edges from the lower to the higher colour in a proper 3-colouring, we obtain a semi-transitive orientation as in \cite{hkp}, and if we reverse all edges, we obtain the other choice. The remaining two prescriptions violate \eqref{eq:part}. If both triangles have outdegree one, then $K=7$, but $f(\{u\})\leq\deg(u)-2=2$ for each quadrilateral $u$, so the partition into three single faces violates the partition inequality. If both triangles have outdegree two, then $K=5$. Taking $L=W$ in \eqref{eq:f} gives $f(T\sm\{u\})\leq9-4-2=3$. The copartition sum is at most nine, whereas $2K=10$.

\paragraph{A seven-vertex obstruction.}
The Mycielski graph $\mu(K_3)$ is not word-representable. Hameed \cite{hameed} proved this result, which also follows from Kitaev and Pyatkin's classification of semi-transitive Mycielski graphs \cite{myc}. The graph is one of the 25 connected non-word-representable graphs on seven vertices \cite[Fig.~3]{ks}. The outdegrees give a short proof. The graph consists of a triangle $abc$, three vertices $p,q,r$ that are adjacent to both ends of the edges $ab$, $bc$ and $ca$, respectively, and a vertex $z$ that is adjacent to $p,q,r$. In the embedding of Figure~\ref{fig:myc} there are four triangular faces, and the central one has an edge in common with each of the other three. By (D), the three outer triangles have the opposite facial sign to the central one, so the outdegrees of the four triangles add up to five or seven. The other three faces are quadrilaterals of outdegree two. The total would be either $5+6=11$ or $7+6=13$, whereas the graph has twelve edges.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=.77cm,line join=round,line cap=round,font=\small]
\coordinate (a) at (0,1.7);\coordinate (b) at (-.56,.46);\coordinate (c) at (.56,.46);
\coordinate (p) at (-2,0);\coordinate (q) at (0,-.36);\coordinate (r) at (2,0);\coordinate (z) at (0,-1.7);
\fill[black!12] (a)--(b)--(c)--cycle;
\draw (a)--(b)--(c)--cycle (a)--(p)--(b) (b)--(q)--(c) (c)--(r)--(a) (p)--(z)--(r) (q)--(z);
\foreach \v/\place in {a/above,p/left,q/right,r/right,z/below}{\fill (\v) circle(1.6pt) node[\place] {$\v$};}
\fill (b) circle(1.6pt) node[below left,inner sep=2pt,yshift=-1.5pt] {$b$};
\fill (c) circle(1.6pt) node[below right,inner sep=2pt,yshift=-1.5pt] {$c$};
\end{tikzpicture}
\caption{The graph $\mu(K_3)$. The central triangle $abc$ has an edge in common with each of the other three triangles. The exterior face is one of the three quadrilaterals.}\label{fig:myc}
\end{figure}

\section{A formulation with face weights}\label{sec:weights}
The criterion can also be expressed by real weights on the faces and inequalities for cycles. This form needs neither prescriptions nor terminal pieces. For an oriented simple cycle $C$ in a graph embedded on the sphere, let $b(C)$ be the total weight of the faces to its left, and for a set $S$ of faces write $b(S)=\sum_{F\in S} b(F)$. Pretzel and Youngs \cite{py} characterized the functions on cycles that are the flow differences of orientations, and for plane graphs duality turns flow differences into net outdegrees \cite{propp}. Here the values on triangles determine the prescription. A feasible system of weights guarantees an orientation realizing those triangle signs. Its imbalance on a longer cycle $C$ may differ from $b(C)$. For example, on a five-cycle the two face weights $\tfrac12$ and $-\tfrac12$ satisfy the bounds below, whereas every orientation has integral imbalance.

\begin{cor}\label{cor:frac}
A finite simple plane graph is word-representable if and only if there are real face weights with total zero such that every simple cycle $C$ of length $\ell$ satisfies
\[
 |b(C)|\leq
 \begin{cases}
  \ell-2,& V(C)\text{ induces a clique},\\
  \ell-4,& \text{otherwise},
 \end{cases}
 \qquad |b(C)|=1\ \text{for every triangle }C .
\]
\end{cor}
\begin{proof}
Let a semi-transitive orientation be given. The weight of a face is the number of forward steps minus the number of backward steps on its boundary, summed over all its boundary walks. Every edge occurs once in each direction in these walks, even if both of its sides belong to the same face. Hence the total weight is zero, and in the sum over the faces to the left of a cycle $C$ the contributions of all edges cancel except those of $C$. Thus $b(C)$ is the number of forward edges minus the number of backward edges of $C$. Since there is at least one edge in each direction, and at least two if $V(C)$ is not a clique, the bounds follow, and on every triangle we get $b(C)=\pm1$.

Conversely, let weights with these properties be given. If a triangle $C$ is traversed in the other direction, $b(C)$ changes its sign, because the total weight is zero. We therefore prescribe on every triangle the direction in which $b(C)=+1$. To verify (D) and (K), we first extend $b$ additively. Every oriented simple cycle is the sum, over the integers, of the oriented boundaries of the faces to its left. Indeed, the internal edges cancel in opposite pairs by the shore description in Lemma~\ref{lem:cuts} (see also \cite[\S4.5]{diestel}). If an integral combination of face boundaries vanishes, the two faces at every edge have the same coefficient, and since the dual graph is connected, all coefficients are equal. Such a combination does not change the sum of the weights, because the total weight is zero. Hence $b$ extends additively from the faces to all integral combinations of oriented cycles.

In a diamond, traverse the two triangles so that both run through the common edge in the same direction. Their difference is then the oriented four-cycle around the diamond, whose vertex set is not a clique, so its value is zero. The two triangles thus have the same value, which is (D). Next, consider a $\cl$. It divides the sphere into four regions, and the boundaries of these regions, traversed with the region on the left, have the values $\pm1$ with sum zero. Two of them are therefore $+1$ and two are $-1$, and Lemma~\ref{lem:local} gives (K).

It remains to verify \eqref{eq:part}. If we restrict the embedding to an induced piece, faces are merged across the deleted edges, and we give each merged face the sum of the weights of the faces that it contains. A cycle in the piece does not use any deleted edge, so the total weight to its left is the same as before. In particular, a new triangular face that arises from a split receives the total weight of the side that was removed. For a terminal piece other than $K_3$ and $\cl$ we put $x(F)=(\deg(F)+b(F))/2$ for every face $F$. The total of $x$ is $m$. If the boundary of a shore $S$ has $d$ edges, then
$x(S)-i(S)=(d+b(S))/2$ and $g(S)-x(S)=(d-b(S))/2$. As in the proof of Lemma~\ref{lem:cuts}, the boundary splits into simple cycles, and by additivity $b(S)$ is the sum of their values. A cycle of length $\ell$ contributes at most $\ell-2$ in absolute value, and at most $\ell-4$ if its vertex set is not a clique. Two or more cycles therefore give $|b(S)|\leq d-4$. For a single cycle the same estimate holds unless it is a triangle, in which case $h(S)=1$. Thus $|b(S)|\leq d-2h(S)$ in all cases, giving \eqref{eq:cut}. On the triangular faces, $x$ has the prescribed values. By Proposition~\ref{prop:integer} the prescription satisfies \eqref{eq:part} on every such piece, and the graph is word-representable by Theorem~\ref{thm:main}.
\end{proof}

\section{Arbitrarily many parts are needed}\label{sec:parts}
For the triangular prism the partition into three singletons detects a failed prescription. Can the number of parts needed to detect a failure be bounded independently of the graph? The next family rules out such a bound.

\begin{thm}\label{thm:sharp}
For every integer $t\geq3$ there is a $\cl$-free terminal piece with $3t+1$ vertices, $7t-1$ edges and $t$ nontriangular faces. It is not word-representable. It admits a prescription satisfying \textup{(D)} and \textup{(K)} that passes every test \eqref{eq:part} with fewer than $t$ parts, but fails the copartition inequality for the partition into single faces by one unit. The reversed prescription passes the same smaller tests and fails the partition inequality for single faces by one unit.
\end{thm}
\begin{proof}
\emph{Construction.}
We start with a wheel with hub $H$ and with the rim
\[
 A_0,B_0,A_1,B_1,\ldots,A_{t-1},B_{t-1}
\]
in counterclockwise order, where subscripts are read modulo $t$. Outside each edge $B_{i-1}A_i$ we add a new vertex $V_i$ that is adjacent to both ends of the edge. Finally, we join the new vertices by the exterior path $V_0,V_1,\ldots,V_{t-1}$, without the edge $V_{t-1}V_0$. The graph is shown in Figure~\ref{fig:wheel} for $t=4$. The wheel has $4t$ edges, the new triangles add $2t$ and the path $t-1$. The graph is 2-connected, because the wheel stays connected if any one vertex is deleted, and every remaining $V_i$ still has a neighbour on the rim.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,line cap=round,line join=round,scale=.88]
\coordinate (H) at (0,0);
\foreach \i in {0,...,3}{
  \coordinate (V\i) at ({45+90*\i}:3.08);
  \coordinate (A\i) at ({67.5+90*\i}:1.91);
  \coordinate (B\i) at ({112.5+90*\i}:1.91);
}
\foreach \i/\j in {0/3,1/0,2/1,3/2}{
  \fill[black!13] (H)--(B\j)--(A\i)--cycle;
  \draw (H)--(A\i)--(B\i)--(H) (B\j)--(A\i)--(V\i)--(B\j);
}
\draw[thick] (V0) arc(45:315:3.08);
\foreach \i in {0,...,3}{
  \foreach \z in {A,B,V}{\fill (\z\i) circle (1.65pt);}
  \node at ({45+90*\i}:3.48) {$V_{\i}$};
  \node at ({90+90*\i}:2.61) {$T_{\i}$};
}
\node[draw,circle,fill=white,inner sep=.65pt,font=\footnotesize] at (H) {$H$};
\node at (.59,2.10) {$A_0$};
\node at (-.59,2.10) {$B_0$};
\node at (2.19,.53) {$B_3$};
\node at (90:1.12) {$P_0$};
\node at (45:1.14) {$M_0$};
\node at (45:2.22) {$Q_0$};
\begin{scope}[shift={(5.25,0)}]
  \foreach \name/\x/\y/\lab in {q/0/0/Q_i,p/3/0/P_i,m/1.5/1.65/M_i,
    n/4.5/1.65/M_{i+1},u/-1.5/-1.65/T_{i-1},v/1.5/-1.65/T_i}{
    \node[inner sep=3pt] (\name) at (\x,\y) {$\lab$};}
  \draw (u)--(q)--(m)--(p)--(n) (q)--(v)--(p);
\end{scope}
\end{tikzpicture}
\caption{Left: the graph for $t=4$. The shaded faces are the $M_i$, and $T_3$ is the exterior face. Right: the six dual edges at $Q_i$ and $P_i$.}\label{fig:wheel}
\end{figure}

If each face is read with the face on the left, the triangular faces are
\[
 P_i=(H,A_i,B_i),\qquad M_i=(H,B_{i-1},A_i),\qquad Q_i=(V_i,A_i,B_{i-1}).
\]
Consecutive vertices of the path have no common neighbour, so no edge of the path lies in a triangle, and these faces are all triangles of the graph. Label $H$ and the $V_i$ by $0$, the $A_i$ by $1$ and the $B_i$ by $2$. These labels are distinct on every triangle, although the endpoints of each path edge both have label $0$. A $\cl$ would require four distinct labels, so none occurs. Since all triangles are faces, the graph is a terminal piece. Its other faces are
\[
 T_i=(V_i,V_{i+1},B_i,A_i)\quad(0\leq i<t-1),\qquad
 T_{t-1}=(V_{t-1},V_{t-2},\ldots,V_0,B_{t-1},A_{t-1}).
\]
They have the degrees $4,\ldots,4,t+2$, with sum $5t-2$.

\emph{The two prescriptions.}
Read each triangle in increasing order of its labels. This satisfies (D), since the two third vertices at a common edge have the same label. This gives $a$ the values $2,1,2$ on $P_i,M_i,Q_i$, and hence $K=2t-1$. Each $M_i$ has a common edge with $P_{i-1}$, $P_i$ and $Q_i$, so the triangular faces are connected through common edges. By (D), triangular faces with a common edge have opposite facial signs. The only other prescription that satisfies (D) is therefore the reversed one, for which the remaining total is $K'=3t-1$.

\emph{A bound for every set of terminals.}
We use the first prescription. Let $\varnothing\ne X\subsetneq T$ and $k=|X|$. If we pass to the complement of the set in \eqref{eq:f} and put $U=W\sm L$, we obtain
\[
 f(T\sm X)=K-2-\max_{U\subseteq W}\bigl(i(X\cup U)-a(U)\bigr).
\]
Let $x_i,p_i,m_i,q_i$ be equal to one if $T_i,P_i,M_i,Q_i$, respectively, belong to $X\cup U$, and equal to zero otherwise. The dual edges between two terminals form a star with centre $T_{t-1}$, and we write $s_X$ for the number of its edges with both ends in $X$, so $s_X\leq k-1$. Every other dual edge is incident with exactly one face of the form $P_i$ or $Q_i$, as the right part of Figure~\ref{fig:wheel} shows. Hence
\[
 i(X\cup U)-a(U)=s_X+
 \sum_i\bigl[p_i(m_i+m_{i+1}+x_i-2)
       +q_i(m_i+x_{i-1}+x_i-2)-m_i\bigr].
\]

We call $i$ \emph{interior} if $x_{i-1}=x_i=x_{i+1}=1$, and show that the sum over $i$ is at most the number of interior indices. The term with $p_i$ is positive only if $m_i=m_{i+1}=x_i=1$, and it is then equal to one. For every index $j$, the term with $q_j$ and the term $-m_j$ add up to at most zero. Suppose now that the term with $p_i$ is positive and that $i$ is not interior. Let $j=i$ if $x_{i-1}=0$, and $j=i+1$ otherwise. Then $m_j=1$ and exactly one of $x_{j-1}$ and $x_j$ is equal to one, so the term with $q_j$ and the term $-m_j$ add up to at most $-1$, which cancels the positive term. The index $i$ is the unique member of $\{j-1,j\}$ with $x_i=1$. Hence distinct positive terms are paired with distinct indices $j$. This proves the bound.

A nonempty proper subset of the cyclic index set splits into runs of consecutive indices, and a run of length $r$ contains $\max(r-2,0)$ interior indices. There are therefore at most $\max(k-2,0)$ interior indices, and we obtain
\[
 f(T\sm X)\geq K-2-s_X-\max(k-2,0)
             \ \geq\ K-2k+\mathbf{1}_{k\geq2}.
\]
Consider a partition of $T$ into $s$ parts with $2\leq s<t$. Some part has at least two elements, so if we add this bound over all parts, the copartition sum is at least $sK-2t+1=(s-1)K$. For the partition inequality, we apply the bound to complements. This gives $f(Y)\geq2|Y|$, except if $T\sm Y$ is a single face, in which case $f(Y)\geq2|Y|-1$. Since $t\geq3$, at most one part has this exception, and the partition sum is at least $2t-1=K$.

\emph{Single faces and the reversed prescription.}
For $u\in T$ write $d_u=\deg_D(u)$. We claim that
\begin{equation}
 f(\{u\})=d_u-2,\qquad f(T\sm\{u\})=K-2. \label{eq:closed}
\end{equation}
In the second equality, the bound above with $k=1$ shows that the left-hand side is at least $K-2$, and the choice $U=\varnothing$ in the maximum shows that it is at most $K-2$. For the first equality we take $X=T\sm\{u\}$, so $k=t-1$. We have $s_X=t-2$ if $u$ is a leaf of the star, and $s_X=0$ if $u$ is its centre. The bound that still contains $s_X$ then gives $f(\{u\})\geq2$ and $f(\{u\})\geq t$, respectively, which is $d_u-2$ in both cases. The choice $L=\varnothing$ in \eqref{eq:f} shows that $f(\{u\})\leq d_u-2$.

Now we compare the two prescriptions. Put $d(Y)=\sum_{u\in Y}d_u$ for $Y\subseteq T$. For the reversed prescription, the value of $a$ on each $w\in W$ is replaced by $3-a(w)$, and the corresponding quantities are
\[
 K'=d(T)-K,\qquad f'(Y)=d(Y)-K+f(T\sm Y).
\]
The first equality holds because $2m=3|W|+d(T)$. For the second one we use $g(S)=\sum_{u\in S}\deg_D(u)-m+g(V(D)\sm S)$ and replace $L$ by $W\sm L$ in the minimum. It follows that the difference between the two sides of the partition inequality for one prescription is the same as the difference for the copartition inequality for the other one. The reversed prescription therefore also passes all tests with fewer than $t$ parts, and \eqref{eq:closed} holds for it with $f'$ and $K'$.

For the first prescription and the partition into single faces, the copartition sum is $t(K-2)=(t-1)K-1$, which is one less than required, while the partition sum is $3t-2\geq K$. For the reversed prescription, it is the partition sum that is one less than required. Both prescriptions fail, so the graph is not word-representable by Theorem~\ref{thm:main}.
\end{proof}

\section{Formal proof and finite checks}\label{sec:lean}

\paragraph{The Lean proof.}
The Lean~4 formalization \cite{lean} proves all the numbered results for graphs of arbitrary finite order, using Mathlib \cite{mathlib} and the rotation model of Section~\ref{sec:intro}. The equivalence between representing words and semi-transitive orientations \cite{hkp} comes from PaperLib \cite{paperlib}. Halld\'orsson \cite{lax} has also formalized this equivalence. The following table identifies the relevant declarations.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Result & Theorems in Lean\\
\midrule
Theorem~\ref{thm:main}, criterion & \texttt{PW.Paper.block\_criterion}, \texttt{PW.Paper.realization}\\
Theorem~\ref{thm:main}, operations & \texttt{PW.Paper.recognition\_time}, \texttt{PW.Paper.fixed\_signs}\\
Lemma~\ref{lem:local} & \texttt{PW.lemma\_two\_diamond}, \texttt{PW.Paper.lemma\_two\_tetrahedron}\\
Lemma~\ref{lem:short} & \texttt{PW.lemma\_three}\\
Lemma~\ref{lem:cuts} & \texttt{PW.Terminal.lemma\_four}\\
Lemma~\ref{lem:pure} & \texttt{PW.Terminal.lemma\_five}, \texttt{PW.Net.zeroTotal}\\
Proposition~\ref{prop:integer} & \texttt{PW.Terminal.proposition\_six}, \texttt{PW.Terminal.real\_to\_integral}\\
Corollary~\ref{cor:frac} & \texttt{PW.Paper.corollary\_seven}, \texttt{PW.Paper.real\_weights}\\
Theorem~\ref{thm:sharp} & \texttt{PW.Paper.sharpness}\\
Theorem~\ref{thm:sharp}, reversal & \texttt{PW.Wheel.reverse\_smaller}, \texttt{PW.Wheel.reverse\_deficit}\\
Certificates & \texttt{PW.Paper.certificate}\\
\bottomrule
\end{tabular}
\end{center}
The formal version of Theorem~\ref{thm:main} includes the existence of a decomposition into terminal pieces. The proofs use only propositional extensionality, classical choice and the soundness of quotients. The formalization takes spherical rotations as its definition of planarity. The equivalence of this definition with the existence of a drawing in the plane lies outside its scope.

\paragraph{Certificates.}
Suppose (D) and (K) hold. To certify failure of \eqref{eq:part}, give the piece, partition, violated inequality and a set $L\subseteq W$ for each term. Substitution in \eqref{eq:f} bounds each term from above. A sum below the required threshold proves failure, and choosing minimizers yields such a certificate whenever a test fails. A valid circular order certifies the prescription it induces. For short proofs of non-word-representability by branching on edge orientations, see \cite{ks,kz}.

\paragraph{Enumeration.}
We tested all simple 2-connected planar graphs on three to nine vertices. We generated maximal planar graphs by Wagner flips \cite{wagner}, then deleted edges in all ways preserving 2-connectivity. Every target graph extends to a triangulation on the same vertices, so deleting the added edges in any order reaches it. For maximal planar graphs of order at least four, Whitney's theorem \cite[\S4.3]{diestel} gives uniqueness of the embedding up to reflection. We used exhaustive individualization and equitable refinement \cite{mckay} to retain one representative per isomorphism class. The counts agree with \cite[eq.~(116)]{count} and OEIS A021103 \cite{oeis}.

For each graph we enumerated all circular orders without bad cycles. The prescriptions they induced agreed exactly with those passing the criterion. The last two columns count prescriptions across all graphs of each order. The only negative instance on six vertices was $W_5$ \cite[\S6.1]{kit}.
\begin{center}
\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
$|V|$ & Graphs & Word-representable & Prescriptions & Realizable\\
\midrule
3 & 1 & 1 & 2 & 2\\
4 & 3 & 3 & 21 & 9\\
5 & 9 & 9 & 200 & 22\\
6 & 44 & 43 & 2,843 & 113\\
7 & 294 & 277 & 67,223 & 823\\
8 & 2,893 & 2,653 & 1,929,596 & 8,960\\
9 & 36,496 & 32,286 & 72,102,694 & 122,084\\
\midrule
Total & 39,740 & 35,272 & 74,102,579 & 132,013\\
\bottomrule
\end{tabular}
\end{center}
For graphs on at most seven vertices we also checked the orientation induced by each linear order directly for semi-transitivity. The archive gives a circular order for each of the $132{,}013$ realizable prescriptions and a certificate for each of the $6{,}808$ that pass (D) and (K) but fail \eqref{eq:part}. For Theorem~\ref{thm:sharp} we tested both prescriptions and every partition for $3\leq t\leq10$, computing $f$ by integer minimum cuts. The Lean proof is independent of these calculations. Akg\"un et al.\ \cite{agkz} counted connected non-word-representable graphs on up to eleven vertices without imposing planarity.

\section{Concluding remarks}\label{sec:remarks}
The factor $2^c$ in Theorem~\ref{thm:main} comes from choosing one sign per component of the auxiliary graph. Can word-representable planar graphs be recognized in polynomial time? A second open problem is to characterize their minimal forbidden induced subgraphs, as Roy and Hariharasubramanian \cite{roy} did for near-triangulations.

\paragraph{Use of AI tools.}
GPT-6.2 Astra made the main contribution to the proof. AI tools also assisted with the research, programming, Lean formalization and writing. The author takes responsibility for the content. The results have not been independently reviewed.

\paragraph{Data availability.}
The \href{https://zenodo.org/records/25616837}{archive} contains the manuscript and \LaTeX{} source (\texttt{Preprint/}), Lean project (\texttt{PlanarWords/}), and programs and certificates (\texttt{Checks/}). The README files give the verification commands.

\clearpage
\appendix
\section{An integral vector by coordinate elimination}\label{app:integral}

We prove the special case of the theorem of Fujishige \cite{fuj}, \cite[Thm.~49.10]{sch} that is used in Proposition~\ref{prop:integer}. Let $K$ be an integer and $f$ an integer-valued crossing-submodular function on the nonempty proper subsets of a finite nonempty set $E$. We extend it by $f(\varnothing)=0$ and $f(E)=K$, and define
\[
 f^*(A)=f(E\sm A)-K.
\]
Then $f^*$ is also crossing-submodular, and the same construction for $f^*$ with the total $-K$ gives back $f$. The \emph{$f$-cost} of a partition is the sum of the values of $f$ over its parts, and similarly for $f^*$. Assume the partition and copartition bounds \eqref{eq:part} on $E$. Equivalently, every partition of $E$ has $f$-cost at least $K$ and $f^*$-cost at least $-K$. Both bounds hold with equality for the one-part partition. We construct an integer vector $y$ with $y(E)=K$ and $y(A)\leq f(A)$ for every $A\subseteq E$.

\paragraph{Two partitions of the same subset.}
Let two partitions of the same set $S\subseteq E$ be given. We show by induction on $|S|$ that the $f$-cost of the first plus the $f^*$-cost of the second is nonnegative. For $S=\varnothing$ both partitions are empty. Suppose first that a part $A$ of the first partition and a part $B$ of the second intersect, and that neither of them contains the other. Then
\[
 f(A)+f^*(B)\ \geq\ f(A\sm B)+f^*(B\sm A).
\]
If $A\cup B\ne E$, this is crossing-submodularity for $A$ and $E\sm B$, and if $A\cup B=E$, both sides are equal. If we replace the two parts by $A\sm B$ and $B\sm A$, the total cost does not increase, and we obtain two partitions of $S\sm(A\cap B)$, so the claim follows by induction.

In the remaining case, whenever two parts intersect, one contains the other. Let $A$ be a part that is maximal under inclusion among all parts of both partitions. Since the roles of $f$ and $f^*$ can be exchanged, we may assume that $A$ belongs to the first partition. The parts of the second partition that meet $A$ then form a partition of $A$. Together with the part $E\sm A$, if $A\ne E$, they form a partition of $E$, and the lower bound for its $f^*$-cost shows that the parts inside $A$ have $f^*$-cost at least $-f(A)$. Hence $A$ and these parts together have a nonnegative cost. We remove them and apply induction to the rest.

\paragraph{Choosing one coordinate.}
Fix $p\in E$ and put $S=E\sm\{p\}$. Let $m_0$ be the minimum $f$-cost of a partition of $S$, where for $S=\varnothing$ the empty partition has cost zero. Set $t=K-m_0$ and choose $y(p)=t$. Every partition of $S$ has $f$-cost at least $K-t$. Pairing an $f$-minimizing partition with any second partition of $S$ shows that the latter has $f^*$-cost at least $-m_0=t-K$. If we add the part $\{p\}$ to a partition of $f$-cost $m_0$, we obtain a partition of $E$, so $t\leq f(\{p\})$. Moreover, $m_0\leq f(S)$ gives $-t\leq f^*(\{p\})$.

Write $A+p=A\cup\{p\}$. Once $y(p)=t$ is fixed, the bounds for the other coordinates are $y(A)\leq F(A)$ with
\[
 F(A)=\min\{f(A),f(A+p)-t\},\qquad A\subseteq S.
\]
By the inequalities above, $F(\varnothing)=0$ and $F(S)=K-t$. The function $F$ is again crossing-submodular. To see this, extend two crossing subsets of $S$, with or without $p$, to sets that attain the minimum. These sets still cross in $E$, and their intersection and union are extensions of the intersection and the union in $S$. Since $p$ occurs equally often on both sides of the inequality, the terms with $t$ cancel.

\paragraph{Preserving the partition bounds.}
To use induction, we have to show that $F$ satisfies the two bounds for partitions of $S$. For each part of a given partition, choose an expression that attains the minimum in the definition of $F$, and mark the part if this expression contains $p$. Two marked parts $A$ and $B$ can be replaced by their marked union without increasing the cost, because
\[
 f(A+p)+f(B+p)\ \geq\ f((A\cup B)+p)+t.
\]
If $A\cup B\ne S$, this follows from crossing-submodularity and $f(\{p\})\geq t$, since $A+p$ and $B+p$ have the intersection $\{p\}$. If $A\cup B=S$, it is the same as $f^*(A)+f^*(B)\geq t-K$, which is the lower bound for the $f^*$-cost on $S$. The union keeps the expression with $p$, whether or not it attains the minimum. We continue until at most one part is marked. If there is a marked part, we add $p$ to it and obtain a partition of $E$ whose $f$-cost is the current cost plus $t$, so the current cost is at least $K-t$. If there is none, this follows from the lower bound for the $f$-cost on $S$.

The dual function of $F$ on $S$ is $A\mapsto\min\{f^*(A),f^*(A+p)+t\}$, so the same argument with $f^*$, $-K$ and $-t$ gives the other bound. By induction on $|E|$, there is an integer vector on $S$ with total $K-t$ that satisfies the bounds given by $F$, where for $S=\varnothing$ we take the empty vector. Together with the integer $y(p)=t$ it has the total $K$, and by the two terms in the minimum it satisfies $y(A)\leq f(A)$ for every $A\subseteq E$.

\section{Recognition using only adjacency}\label{app:algorithm}

We prove the bound on the number of operations in Theorem~\ref{thm:main}. The algorithm reads only the adjacency relation on $n$ labelled vertices, and planarity is used only in the proof that it is correct.

\paragraph{Generating the prescriptions.}
Every triangle can be written as an ordered triple in six ways. A cyclic shift preserves the sign, a transposition reverses it, and a relation from (D) preserves it if the common edge is read in the same direction in both triangles. Keep all these links but temporarily ignore whether they preserve or reverse the sign. The six presentations of each triangle are connected, and the links from (D) join triangles exactly as in the auxiliary graph of Theorem~\ref{thm:main}. Thus there are $c$ components. In each component we fix one triple as a representative and keep track of the parity of the number of reversals along paths from it to every other triple. For each of the $2^c$ assignments of signs to the representatives, we compute the sign of every triple using the parity along a chosen path, and check the rules for cyclic orders, (D) and (K). If a triple can be reached with both parities, there is no consistent assignment on its component. Conversely, every consistent assignment is found from the signs of its representatives.

\paragraph{The integer system.}
Fix a prescription that passes these local tests. For a triangle read as $(x,y,z)$ let $b_{xyz}=(3-\sigma(x,y,z))/2$. This is the number of steps in $x\to y\to z\to x$ that have to go against the orientation, so a triangular face that is read as $(x,y,z)$ with the face on the left has the outdegree $3-b_{xyz}$. We use the parameters
\[
 N=(n+1)n^2,\qquad q=(2n+1)n^2,\qquad
 B=n^2+1,\qquad R=4NB,\qquad C=R+3BR+1 .
\]
The system has $N$ columns and $q$ rows. In each piece $B$ bounds both the number of faces and the size of any dual cut. We choose the scale $C$ so that a failure of a partition inequality by one unit cannot be lost in the accumulated errors. Introduce a variable $d_{xy}$ for each ordered pair of vertices and impose
\[
\begin{aligned}
 d_{xy}+d_{yx}&=C                 &&(xy\in E(G)),\\
 d_{xy}+d_{yx}&\geq2C             &&(x\ne y,\ xy\notin E(G)),\\
 d_{xz}&\leq d_{xy}+d_{yz}       &&(x,y,z\ \text{distinct},\ yz\in E(G)),\\
 d_{xy}+d_{yz}+d_{zx}&=Cb_{xyz}  &&(xyz\ \text{a triangle}).
\end{aligned}
\]
We turn the inequalities into equations with one slack variable for each ordered triple. The triple $(x,x,y)$ is used for a nonedge and $(x,y,z)$ for the third condition, and the slack is subtracted from the larger side. All variables, including the slacks, have to be integers in $[0,4C]$. If we allow unused rows $0=0$, there is one row for each ordered pair and there are two for each ordered triple, so the system has $q$ rows and $N$ columns, with entries in $\{-1,0,1\}$.

If the prescription is realized by a semi-transitive orientation, the system has a solution. Let a step along an edge cost zero if it follows the orientation and one if it goes against it, and let $d_{xy}$ be $C$ times the minimum cost of a walk from $x$ to $y$, where we use two if this cost is larger than two or if there is no walk. For an edge, the costs in the two directions are zero and one, because the orientation is acyclic. A closed walk with at least one step and with cost at most one has exactly one step against the orientation. The rest of it is a directed path whose ends are adjacent, so its vertices form a clique. Two nonadjacent vertices therefore never lie on such a walk, which gives the second condition. Concatenating walks gives the third condition, since truncating nonnegative distances at two preserves the triangle inequality. Counting steps against the orientation gives the last condition. The slacks are at most $4C$.

\paragraph{Finding an approximate solution.}
We use the relaxation method for linear inequalities \cite{agmon,ms} in a variant with unit steps and clipping. We start with the zero vector $z$ and scan the rows for a row $a\cdot z=h$ whose residual $\delta=a\cdot z-h$ satisfies $|\delta|>N$. If there is no such row, we accept the prescription. Otherwise we replace $z$ by $z-\operatorname{sgn}(\delta)a$, clip each coordinate to $[0,4C]$, and scan again. If none of the first $N(4C)^2+1$ scans accepts, we reject the prescription.

A prescription that can be realized is never rejected. To see this, let $z^*$ be an exact solution in the box. Before clipping, a correction changes $\|z-z^*\|^2$ by $-2|\delta|+\|a\|^2<0$, since $\|a\|^2\leq N$, and clipping cannot increase the distance. The squared distance is an integer that is at most $N(4C)^2$ at the start, so there are at most $N(4C)^2$ corrections before a scan accepts.

\paragraph{From residuals to cut bounds.}
Suppose a scan accepts. As the slacks are nonnegative, each of the conditions above holds with an additive error of at most $N$ in the required direction. For each edge we choose a reference direction $xy$ and put $e_{xy}=d_{xy}$ and $e_{yx}=C-d_{xy}$, so that $|e_{uv}-d_{uv}|\leq N$ in both directions. We consider walks in which a step from $u$ to $v$ has the cost
\[
 \tau_{uv}=e_{uv}+3N\geq d_{uv}+2N .
\]
For a fixed vertex $x$, put $\pi(x)=0$ and $\pi(y)=d_{xy}+N$ for $y\ne x$. Every step satisfies $\pi(v)\leq\pi(u)+\tau_{uv}$. If $x,u,v$ are distinct, this follows from the third condition with its error, and otherwise from the estimate for $\tau_{uv}$ and the fact that all variables are nonnegative. Hence a walk from $x$ to $y\ne x$ costs at least $d_{xy}+N$. Splitting a nontrivial closed walk at the ends of an edge $xy$ gives a cost of at least $d_{xy}+d_{yx}+2N\geq C$. If the walk contains two distinct nonadjacent vertices, splitting there gives a cost of at least $2C$.

Consider a terminal piece other than $K_3$ and $\cl$ with $|T|\geq2$. For each edge take both directions. Assign the signed quantity $C-e_{uv}$ to the face on the left of the traversal $uv$, and let $Z(S)$ be the sum over the faces in $S$. The two directions of an edge together give the amount $C$, so $Z(V(D))=Cm$. If the boundary of $S$ is directed with $S$ on the left, then
\[
 \sum_{uv\in\partial S}e_{uv}=C g(S)-Z(S).
\]
For a triangular face $w$, the error of the last condition and the errors on the three edges give $|Z(\{w\})-Ca(w)|\leq4N$. By Euler's formula, and since the graph is simple, the number of faces and the length of the boundary of any cut are at most $B$. Consequently
\[
 |Z(L)-Ca(L)|\leq R\quad(L\subseteq W),\qquad |Z(T)-CK|\leq R .
\]

Now let $S$ be a set of faces such that both shores meet $T$. Its boundary consists of at least two cycles, or of a single cycle that is not a triangle. In the second case, the cycle contains two vertices that are not adjacent in the original graph, because the piece is a $\cl$-free induced subgraph. In both cases the boundary costs at least $2C$ with respect to $\tau$. The additional $3N$ on each edge add up to at most $3NB\leq R$, and it follows that
\[
 Z(S)\leq C\bigl(g(S)-2\bigr)+R.
\]
We use this for $S=Y\cup L$ with $\varnothing\ne Y\subsetneq T$ and $L\subseteq W$. If we subtract $Z(L)$ and take the minimum over $L$, we obtain $Z(Y)\leq Cf(Y)+2R$.

\paragraph{Why the decision is exact.}
Let a partition of $T$ into $s\geq2$ parts be given. The sum of $Z$ over the parts is $Z(T)$, and the sum over their complements is $(s-1)Z(T)$. Together with the bounds above, this gives
\[
\begin{aligned}
 C\biggl(K-\sum_j f(X_j)\biggr)&\leq(2s+1)R,\\
 C\biggl((s-1)K-\sum_j f(T\sm X_j)\biggr)&\leq(3s-1)R .
\end{aligned}
\]
Since $s\leq B$, both right-hand sides are smaller than $C$. The left-hand sides are integer multiples of $C$, so they are not positive, and both inequalities in \eqref{eq:part} hold. The first part of Theorem~\ref{thm:main} now gives a realization of the prescription without rounding $z$ to an orientation.

\paragraph{Operation count.}
We tabulate reachability twice, first on triples alone and then on triples paired with a parity bit. There are at most $n^3$ starting triples and at most $2n^3$ states. For each starting triple, on a state space of size $M$ we need at most $M$ rounds. In each round we test all ordered pairs of states for a one-step transition from a reachable state. These are the relation tests in Theorem~\ref{thm:main}. The resulting $O(n^3 M^3)$ bound, together with the choice and comparison of representatives, gives $O((n+1)^{12})$ operations. For each assignment of signs, it takes $O((n+1)^4)$ operations to tabulate all signs and to check the local rules, since by Lemma~\ref{lem:local} each four-clique can be checked with a table of constant size.

It takes $O(qN+N+1)=O((n+1)^6)$ operations to generate the system, and the same bound holds for each scan with its possible correction. As $C=O((n+1)^7)$, there are $O((n+1)^{17})$ scans. One prescription therefore takes $O((n+1)^{23})$ operations, and the whole algorithm takes $O(2^c(n+1)^{23})$ operations, counted as in Theorem~\ref{thm:main}.

\clearpage
\pdfbookmark[1]{References}{references}


\begin{thebibliography}{99}\small\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
\bibitem{agmon} S. Agmon. The relaxation method for linear inequalities. \emph{Canadian Journal of Mathematics} \textbf{6} (1954), 382--392. \href{https://doi.org/10.4153/CJM-1954-037-2}{doi:10.4153/CJM-1954-037-2}.
\bibitem{agkz} \"O. Akg\"un, I. P. Gent, S. Kitaev and H. Zantema. Solving computational problems in the theory of word-representable graphs. \emph{Journal of Integer Sequences} \textbf{22} (2019), Article 19.2.5. \href{https://arxiv.org/abs/1808.01215}{arXiv:1808.01215}.
\bibitem{akm} P. Akrobotu, S. Kitaev and Z. Mas\'arov\'a. On word-representability of polyomino triangulations. \emph{Siberian Advances in Mathematics} \textbf{25}(1) (2015), 1--10. \href{https://doi.org/10.3103/S1055134415010010}{doi:10.3103/S1055134415010010}.
\bibitem{alsh} M. Alshammari. On word-representability of Apollonian graphs. SSRN preprint, 2025.\hfill\break\href{https://doi.org/10.2139/ssrn.5649442}{doi:10.2139/ssrn.5649442}.
\bibitem{cksa} H. Z. Q. Chen, S. Kitaev and B. Y. Sun. Word-representability of face subdivisions of triangular grid graphs. \emph{Graphs and Combinatorics} \textbf{32}(5) (2016), 1749--1761. \href{https://doi.org/10.1007/s00373-016-1693-z}{doi:10.1007/s00373-016-1693-z}.
\bibitem{cksb} H. Z. Q. Chen, S. Kitaev and B. Y. Sun. Word-representability of triangulations of grid-covered cylinder graphs. \emph{Discrete Applied Mathematics} \textbf{213} (2016), 60--70. \href{https://doi.org/10.1016/j.dam.2016.05.025}{doi:10.1016/j.dam.2016.05.025}.
\bibitem{ckk} I. Choi, J. Kim and M. Kim. On operations preserving semi-transitive orientability of graphs. \emph{Journal of Combinatorial Optimization} \textbf{37}(4) (2019), 1351--1366. \href{https://doi.org/10.1007/s10878-018-0358-7}{doi:10.1007/s10878-018-0358-7}.
\bibitem{ckl} A. Collins, S. Kitaev and V. V. Lozin. New results on word-representable graphs. \emph{Discrete Applied Mathematics} \textbf{216} (2017), 136--141. \href{https://doi.org/10.1016/j.dam.2014.10.024}{doi:10.1016/j.dam.2014.10.024}, \href{https://arxiv.org/abs/1307.1810}{arXiv:1307.1810}.
\bibitem{lean} L. de Moura and S. Ullrich. The Lean 4 theorem prover and programming language. \emph{Automated Deduction -- CADE 28}, LNCS \textbf{12699}, Springer, 2021, 625--635. \href{https://doi.org/10.1007/978-3-030-79876-5_37}{doi:10.1007/978-3-030-79876-5\_37}.
\bibitem{diestel} R. Diestel. \emph{Graph Theory}, 5th ed. Springer, 2017. \href{https://doi.org/10.1007/978-3-662-53622-3}{doi:10.1007/978-3-662-53622-3}.
\bibitem{eg} J. Edmonds and R. Giles. A min-max relation for submodular functions on graphs. \emph{Annals of Discrete Mathematics} \textbf{1} (1977), 185--204. \href{https://doi.org/10.1016/S0167-5060(08)70734-9}{doi:10.1016/S0167-5060(08)70734-9}.
\bibitem{ff} L. R. Ford, Jr. and D. R. Fulkerson. Maximal flow through a network. \emph{Canadian Journal of Mathematics} \textbf{8} (1956), 399--404. \href{https://doi.org/10.4153/CJM-1956-045-5}{doi:10.4153/CJM-1956-045-5}.
\bibitem{paperlib} The Formal Papers Authors. Formal Papers: a shared Lean 4 library and formalized paper corpus. Google DeepMind, 2026. \url{https://github.com/google-deepmind/formal-papers}, commit \href{https://github.com/google-deepmind/formal-papers/tree/6fbdced1be1cb1154052f19f5ca64052e32dc819/PaperLib}{6fbdced} (accessed 24 December 2026).
\bibitem{frank} A. Frank. On the orientation of graphs. \emph{Journal of Combinatorial Theory, Series B} \textbf{28} (1980), 251--261. \href{https://doi.org/10.1016/0095-8956(80)90071-4}{doi:10.1016/0095-8956(80)90071-4}.
\bibitem{fuj} S. Fujishige. Structures of polyhedra determined by submodular functions on crossing families. \emph{Mathematical Programming} \textbf{29} (1984), 125--141. \href{https://doi.org/10.1007/BF02592217}{doi:10.1007/BF02592217}.
\bibitem{count} A. Gagarin, G. Labelle, P. Leroux and T. Walsh. Structure and enumeration of two-connected graphs with prescribed three-connected components. \emph{Advances in Applied Mathematics} \textbf{43} (2009), 46--74. \href{https://doi.org/10.1016/j.aam.2009.01.002}{doi:10.1016/j.aam.2009.01.002}.
\bibitem{glen} M. E. Glen. Colourability and word-representability of near-triangulations. \emph{Pure Mathematics and Applications} \textbf{28}(1) (2019), 70--76. \href{https://doi.org/10.1515/puma-2015-0032}{doi:10.1515/puma-2015-0032}.
\bibitem{gk} M. Glen and S. Kitaev. Word-representability of triangulations of rectangular polyomino with a single domino tile. \emph{Journal of Combinatorial Mathematics and Combinatorial Computing} \textbf{101} (2017), 131--144. \href{https://arxiv.org/abs/1503.05076}{arXiv:1503.05076}.
\bibitem{gon} G. Gonthier. Formal proof---the four-color theorem. \emph{Notices of the American Mathematical Society} \textbf{55}(11) (2008), 1382--1393. \url{https://www.ams.org/notices/200811/tx081101382p.pdf}.
\bibitem{hmw} C. E. Haff, U. S. R. Murty and R. C. Wilton. A note on undirected graphs realizable as p.o. sets. \emph{Canadian Mathematical Bulletin} \textbf{13}(3) (1970), 371--374. \href{https://doi.org/10.4153/CMB-1970-070-6}{doi:10.4153/CMB-1970-070-6}.
\bibitem{hak} S. L. Hakimi. On the degrees of the vertices of a directed graph. \emph{Journal of the Franklin Institute} \textbf{279} (1965), 290--308. \href{https://doi.org/10.1016/0016-0032(65)90340-6}{doi:10.1016/0016-0032(65)90340-6}.
\bibitem{lax} M. M. Halld\'orsson. Word representability formalization for Lax. Lean development, 2026.\hfill\break\url{https://github.com/magnusmhalldorsson/hkp-lax} (accessed 24 December 2026).
\bibitem{hkp} M. M. Halld\'orsson, S. Kitaev and A. Pyatkin. Semi-transitive orientations and word-representable graphs. \emph{Discrete Applied Mathematics} \textbf{201} (2016), 164--171. \href{https://doi.org/10.1016/j.dam.2015.07.033}{doi:10.1016/j.dam.2015.07.033}.
\bibitem{hameed} H. Hameed. On semi-transitivity of (extended) Mycielski graphs. \emph{Discrete Applied Mathematics} \textbf{359} (2024), 83--88. \href{https://doi.org/10.1016/j.dam.2024.07.028}{doi:10.1016/j.dam.2024.07.028}.
\bibitem{hauser} J. T. Hauser. On the word-representability of chordal near-triangulations. PhD thesis, Lehigh University, 2025.
\bibitem{kit} S. Kitaev. A comprehensive introduction to the theory of word-representable graphs. \emph{Developments in Language Theory}, LNCS \textbf{10396}, Springer, 2017, 36--67. \href{https://doi.org/10.1007/978-3-319-62809-7_2}{doi:10.1007/978-3-319-62809-7\_2}. The numbers of theorems and sections refer to \href{https://arxiv.org/abs/1705.05924}{arXiv:1705.05924}.
\bibitem{kl} S. Kitaev and V. Lozin. \emph{Words and Graphs}. Springer, 2015. \href{https://doi.org/10.1007/978-3-319-25859-1}{doi:10.1007/978-3-319-25859-1}.
\bibitem{kp} S. Kitaev and A. Pyatkin. On representable graphs. \emph{Journal of Automata, Languages and Combinatorics} \textbf{13}(1) (2008), 45--54. \href{https://doi.org/10.25596/jalc-2008-045}{doi:10.25596/jalc-2008-045}.
\bibitem{kpt} S. Kitaev and A. V. Pyatkin. On semi-transitive orientability of triangle-free graphs. \emph{Discussiones Mathematicae Graph Theory} \textbf{43}(2) (2023), 533--547. \href{https://doi.org/10.7151/dmgt.2384}{doi:10.7151/dmgt.2384}.
\bibitem{myc} S. Kitaev and A. V. Pyatkin. A note on Hameed's conjecture on the semi-transitivity of Mycielski graphs. \emph{Discussiones Mathematicae Graph Theory} \textbf{45} (2025), 1157--1162. \href{https://doi.org/10.7151/dmgt.2575}{doi:10.7151/dmgt.2575}.
\bibitem{line} S. Kitaev, P. Salimov, C. Severs and H. \'Ulfarsson. Word-representability of line graphs. \emph{Open Journal of Discrete Mathematics} \textbf{1}(2) (2011), 96--101. \href{https://doi.org/10.4236/ojdm.2011.12012}{doi:10.4236/ojdm.2011.12012}.
\bibitem{seif} S. Kitaev and S. Seif. Word problem of the Perkins semigroup via directed acyclic graphs. \emph{Order} \textbf{25}(3) (2008), 177--194. \href{https://doi.org/10.1007/s11083-008-9083-7}{doi:10.1007/s11083-008-9083-7}.
\bibitem{ks} S. Kitaev and H. Sun. Human-verifiable proofs in the theory of word-representable graphs. \emph{RAIRO -- Theoretical Informatics and Applications} \textbf{58} (2024), Article 9. \href{https://doi.org/10.1051/ita/2024004}{doi:10.1051/ita/2024004}, \href{https://arxiv.org/abs/2110.05405}{arXiv:2110.05405}.
\bibitem{kz} S. Kitaev and J. Zhong. Algorithms for short human-verifiable proofs of non-word-representability. \emph{Information and Computation} \textbf{313} (2026), 105543. \href{https://doi.org/10.1016/j.ic.2026.105543}{doi:10.1016/j.ic.2026.105543}.
\bibitem{mathlib} The mathlib Community. The Lean mathematical library. \emph{Certified Programs and Proofs (CPP 2020)}, ACM, 2020, 367--381. \href{https://doi.org/10.1145/3372885.3373824}{doi:10.1145/3372885.3373824}.
\bibitem{mckay} B. D. McKay and A. Piperno. Practical graph isomorphism, II. \emph{Journal of Symbolic Computation} \textbf{60} (2014), 94--112. \href{https://doi.org/10.1016/j.jsc.2013.09.003}{doi:10.1016/j.jsc.2013.09.003}.
\bibitem{mt} B. Mohar and C. Thomassen. \emph{Graphs on Surfaces}. Johns Hopkins University Press, 2001.
\bibitem{ms} T. S. Motzkin and I. J. Schoenberg. The relaxation method for linear inequalities. \emph{Canadian Journal of Mathematics} \textbf{6} (1954), 393--404. \href{https://doi.org/10.4153/CJM-1954-038-x}{doi:10.4153/CJM-1954-038-x}.
\bibitem{nw} C. St. J. A. Nash-Williams. On orientations, connectivity and odd-vertex-pairings in finite graphs. \emph{Canadian Journal of Mathematics} \textbf{12} (1960), 555--567. \href{https://doi.org/10.4153/CJM-1960-049-6}{doi:10.4153/CJM-1960-049-6}.
\bibitem{oeis} OEIS Foundation Inc. \emph{The On-Line Encyclopedia of Integer Sequences}, sequence A021103.\hfill\break\url{https://oeis.org/A021103} (accessed 24 December 2026).
\bibitem{pretzel} O. Pretzel. On graphs that can be oriented as diagrams of ordered sets. \emph{Order} \textbf{2} (1985), 25--40. \href{https://doi.org/10.1007/BF00337921}{doi:10.1007/BF00337921}.
\bibitem{py} O. Pretzel and D. Youngs. Cycle lengths and graph orientations. \emph{SIAM Journal on Discrete Mathematics} \textbf{3}(4) (1990), 544--553. \href{https://doi.org/10.1137/0403047}{doi:10.1137/0403047}.
\bibitem{propp} J. Propp. Lattice structure for orientations of graphs. \emph{Electronic Journal of Combinatorics} \textbf{32}(4) (2025), P4.26. \href{https://doi.org/10.37236/9474}{doi:10.37236/9474}.
\bibitem{roy} S. Roy and R. Hariharasubramanian. Characterization of word-representable near-triangulations. Preprint (2026). \href{https://arxiv.org/abs/2605.25733}{arXiv:2605.25733}.
\bibitem{salam} S. M. Salam, N. J. Warrier, D. Chacko, K. Murali Krishnan and Sudeep K.~S. On chordal and perfect plane near-triangulations. \emph{Discrete Applied Mathematics} \textbf{319} (2022), 53--60.\hfill\break\href{https://doi.org/10.1016/j.dam.2020.12.031}{doi:10.1016/j.dam.2020.12.031}.
\bibitem{sch} A. Schrijver. \emph{Combinatorial Optimization: Polyhedra and Efficiency}. Springer, 2003.
\bibitem{wagner} K. Wagner. Bemerkungen zum Vierfarbenproblem. \emph{Jahresbericht der Deutschen Mathematiker-Vereinigung} \textbf{46} (1936), 26--32. \url{https://eudml.org/doc/146109}.
\end{thebibliography}
\end{document}